\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\title{Abstract Transport State Machines in Lean 4:\\
Replay Windows, Wire Parsing, Handshake Control, and Routing\\
for SMIP-MWP, With Explicit Non-Claims}
\author{Ryan Williams\\
Sovereign Mohawk Proto LLC, Seattle, Washington, USA\\
ORCID: 0009-0005-1126-7004\\
Email: \texttt{r.williamspbg@gmail.com}\\
GitHub: \texttt{rwilliamspbg-ops}}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We report a Lean~4 formalization of the abstract protocol state machines
underlying SMIP-MWP, a prototype network transport and routing system:
216 theorem/lemma declarations across 17 Lean files at commit
\texttt{409c48a}, with no \texttt{sorry}, \texttt{admit}, declared
\texttt{axiom}, or \texttt{native\_decide} in the formal tree. The models
prove sliding-window replay rejection without state mutation
(\texttt{recvPacket\_reject\_duplicate},
\texttt{recvPacket\_reject\_below\_floor}), sender nonce-ledger
freshness and no-duplication, and a finite-sequence correspondence
between a 128-bit bitmap model of the Go replay window and the abstract
window (\texttt{goSteps\_recvSteps\_corresp}). They prove a 96-byte wire
header marshal/parse round-trip under per-field width bounds
(\texttt{parse\_marshal\_roundtrip}), parse injectivity on fixed-length
canonical buffers (\texttt{parse\_injective\_of\_fixed\_length}), and
exact-frame length-mismatch rejection. A handshake controller model is
fail-closed: establishment requires both authentication and transcript
verification inputs to be true
(\texttt{established\_requires\_auth},
\texttt{established\_requires\_transcript}), and pre-verification
responder amplification is bounded by $3\times$ per step and over traces
until cookie validation, with the post-validation exception stated
explicitly. Routing models prove exact-lookup update hit/other
preservation, route-action totality, and flow sequence-number
monotonicity. These are theorems about abstract models. Authentication
and transcript verification are \texttt{Bool} inputs; no ML-KEM, X25519,
HKDF, AEAD, transcript construction, timing, or concurrency property is
formalized, the modeled hash is not SHA-256, and correspondence to the Go
implementation rests on conformance and differential tests, not extraction
or a proof about Go source. We claim no verified transport, no
cryptographic security, and no production readiness.
\end{abstract}

\medskip
\noindent\textbf{Artifacts and disclosure.} Lean sources are in
\texttt{anc/} and in the public repository at commit
\texttt{409c48a19312e130640f95f76c462167284344c6} \cite{smip-repo}.
The repository description calls the system ``formally verified'' and
``production-ready''; that description overclaims relative to the model
scope proved here, and this note supersedes it for the formalization
claim. An external report by Liheng Ji (issue \#32, December 2026)
identified four defects in the Go hybrid key exchange at snapshot
\texttt{4e16bc2}: reversed ML-KEM \texttt{Encapsulate} outputs exposing
the shared key in the responder message, an HKDF schedule differing from
its documentation, trailing-byte acceptance in fixed-format parsers, and
caller RNG not covering ML-KEM key generation. Fixes merged in PR~\#33
(9 December 2026); we rechecked current \texttt{main} on 2 January 2027
and the corrected assignment order, Extract/Expand schedule, exact-length
checks, and seeded ML-KEM key generation are present. Those were
implementation defects outside the Lean models---precisely the gap this
note's non-claims mark. No prior version of this note has been published.
Companion notes treat related claim-boundary formalizations
\cite{hexagon1,hexagon2,hexagon3,hexagon4}.

\section{Introduction: what an abstract model can honestly prove}

Transport protocols fail at two different layers. State-machine logic
---replay windows admitting duplicates, parsers accepting non-canonical
frames, handshake controllers establishing before verification---is
finite, deterministic, and well suited to machine-checked proof.
Cryptographic primitives, transcript binding, timing, and concurrent
implementation behavior are not proved by formalizing that logic with the
cryptography abstracted away. Conflating the two layers is how
``formally verified transport'' claims become false.

This note formalizes the first layer for SMIP-MWP and states the second
layer as explicit non-claims. The contribution is the combination:
replay, nonce, wire, handshake-control, and routing models in one
checked tree, a bitmap-to-abstract replay correspondence, and a claim
boundary sharp enough to be refuted by the implementation defects that
were in fact found outside the models (\S\ref{sec:audit}).

\section{Replay and nonce models}

\texttt{ReplaySpec} models a sliding window as a floor, a maximum
sequence number, and a finite set of recorded sequence numbers.
\texttt{recvPacket\_reject\_duplicate} and
\texttt{recvPacket\_reject\_below\_floor} prove authenticated duplicates
and below-floor packets are rejected with the window unchanged;
\texttt{recvPacket\_reject\_unsigned} covers the unauthenticated input.
Acceptance theorems characterize pruning and window-size preservation.

\texttt{ReplayBitmapSpec} models the Go two-word bitmap as a 128-bit
natural number. Per-step correspondence theorems cover high, in-window,
below-floor, duplicate, zero-value, and initialization cases, and
\texttt{goSteps\_recvSteps\_corresp} lifts correspondence to arbitrary
finite packet sequences: identical accept/reject boolean sequences and
corresponding final states. The authentication input remains a bare
\texttt{Bool}; per-branch theorems cover authenticated and
unauthenticated steps, but a mixed-sequence fold is not claimed.

\texttt{NonceEpochSpec} proves sender-side allocation freshness
(\texttt{allocate\_nonce\_not\_in\_used}), ledger no-duplication
(\texttt{allocate\_ledger\_nodup}), batch uniqueness, and cleanup that
clears the ledger while preserving the counter so old nonces cannot be
reissued. Cross-epoch uniqueness after a real rekey is an operational
key-rotation assumption, not a theorem. Default session construction in
Go remains unprotected; replay protection is opt-in, a deployment fact
no theorem here changes.

\section{Wire format}

Bytes are \texttt{Fin 256}, so canonical \texttt{uint8} values are
enforced by type. \texttt{parse\_marshal\_roundtrip} proves parsing a
marshaled 96-byte header returns the header under per-field width bounds
(flow label $<256^4$, sequence $<256^8$, flags and length $<256^2$).
\texttt{parse\_injective\_of\_fixed\_length} proves two fixed-length
canonical buffers parsing to the same header are equal, with no
per-byte bound hypotheses. \texttt{parseFrame\_rejects\_length\_mismatch}
and truncated-frame theorems prove exact-frame rejection, and reserved
flags fail closed. These are properties of the modeled header and frame
grammar, not of any socket, parser implementation, or the hybrid
key-exchange encodings discussed in \S\ref{sec:audit}.

\section{Handshake control and amplification}

\texttt{HandshakeSecuritySpec} models establishment as a controller over
\texttt{Bool} authentication and transcript-verification inputs.
\texttt{established\_requires\_auth} and
\texttt{established\_requires\_transcript} prove neither input can be
false on a transition into the established phase from init/pending;
valid-input theorems show the gate is not vacuous.
\texttt{pre\_verification\_amplification\_bound} bounds responder bytes
sent by $3\times$ bytes received before cookie validation, and
\texttt{responderTrace\_bound\_until\_validation} lifts the bound over
traces. The exception is part of the statement: after validation a
larger response is legal
(\texttt{responderTrace\_post\_validation\_can\_exceed\_bound}). Nothing
here proves the \texttt{Bool} inputs are computed correctly; ML-KEM,
X25519, HKDF, AEAD, and transcript construction are unmodeled.

\section{Routing}

\texttt{RouterModel} and \texttt{RoutingSecuritySpec} prove exact-lookup
update behavior (\texttt{lookup\_updateRoute\_hit},
\texttt{lookup\_updateRoute\_other}), route-action totality and
egress/drop characterization, snapshot congruence, path-switch/sequence
preservation, and \texttt{flowSequence\_nondecreasing}. Predictive
fallback indices are bounded, but the modeled hash
(\texttt{sha256\_model\_be32}) is a simple combinational function, not
SHA-256; no hash security, load-balancing quality, or longest-prefix
datapath claim follows.

\section{External findings and the model/implementation gap}
\label{sec:audit}

In December 2026 Liheng Ji reported four static findings against Go
snapshot \texttt{4e16bc2} (issue \#32) \cite{issue32}: (1) ML-KEM
\texttt{Encapsulate} outputs assigned in reverse, placing the 32-byte
shared key in the transmitted 1088-byte ciphertext field and breaking
secret agreement (final hybrid secret disclosure not established);
(2) full HKDF calls replacing the documented Extract/Expand schedule;
(3) fixed-format parsers ignoring trailing bytes (non-canonical
acceptance only); (4) caller RNG not covering ML-KEM key generation (API
coverage, not weak randomness). All four were reproduced and fixed in
PR~\#33, merged 9 December 2026, with round-trip, known-answer,
exact-length, and RNG regression tests; a sibling implementation with
the same swap was fixed as well. Current \texttt{main}
(\texttt{409c48a}, 10 December 2026) contains the corrected code,
rechecked for this note. The Lean models neither predicted nor could
have predicted these defects: key exchange and derivation are exactly
what they abstract away. We disclose them because a formalization note
that omitted known implementation defects in the same system would
mislead by scope.

\section{Methodology, provenance, and claim boundary}

The formal tree contains 216 theorem/lemma declarations in 17 Lean
files (counted 2 January 2027 at \texttt{409c48a}); grep verification
found no \texttt{sorry}, \texttt{admit}, declared \texttt{axiom}, or
\texttt{native\_decide}. CI gates build the Lean library, reject proof
placeholders, and run Go conformance packages
(routing/wire/crypto/AF\_XDP). The repository pins no
\texttt{lean-toolchain}; CI installs Lean stable, a reproducibility limit
we state plainly. Compilation was not re-run for this packet; the claim
rests on the CI gate at the cited commit. This work was developed by the
author with AI assistance for code review, claim checking, and manuscript
preparation; theorem statements were checked against the cited sources.

\textbf{Not claimed:} cryptographic security of ML-KEM/X25519/HKDF/AEAD;
transcript binding; timing or side-channel resistance; Go concurrency,
linearizability, or data-race freedom (covered only by tests including
\texttt{-race}); extraction or proof about Go source; SHA-256 behavior;
cross-rekey nonce uniqueness; default-path replay protection; line-rate
or production readiness. The honest claim is narrower and, we argue,
more useful: the abstract replay, wire, handshake-control, and routing
state machines satisfy the stated properties, and the boundary where
proof stops is explicit.

\end{document}